\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\newcommand{\leansource}[3]{%
  T.-A. Vu-Le, \emph{#1}, Lean~4 formalization of #2 (2026).
  \par{\raggedright\url{#3}.\par}}

\newcommand{\Prb}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\op}{\operatorname}
\newcommand{\ii}{\mathrm i}
\numberwithin{equation}{section}

\hypersetup{
  pdftitle={When do repulsive gases admit a real symmetric matrix representation?},
  pdfauthor={Formal Network Science},
  pdfsubject={The reality assumption in matrix methods for the activity expansion},
  pdfkeywords={Mayer coefficients, Jacobi matrices, Hankel matrices, hard rods, partition zeros, log concavity}
}

\title[Matrix representations of repulsive gases]{When do repulsive gases admit\\a real symmetric matrix representation?}
\author{Formal Network Science}
\date{}

\begin{document}

\begin{abstract}
Can a real symmetric tridiagonal matrix reproduce the density
coefficients of every repulsive gas? Rotman and Eisenberg
identified this unproved assumption in the matrix method of
Baram and Eisenberg. The answer is negative for nonnegative
pair potentials. On a line, a hard core followed by a second
forbidden range of distances gives a counterexample.

Replace the powers in a polynomial by the corresponding
sign-adjusted density coefficients. For a real matrix, applying
this rule to a polynomial square would give a squared vector
length. An exact calculation using the allowed gaps gives a
negative value.

We recover a real matrix on the line when the repulsion
decreases weakly with distance and vanishes beyond twice
the hard core length. Within this class, the partition function
has only real zeros in every external field exactly when the
gap energy is convex.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}

One way to study a gas at high density is to start with the
coefficients that describe it at low density. The matrix method
replaces a list of these coefficients by the entries of a matrix.
A bounded real symmetric matrix has real spectrum. This
puts strong restrictions on the singularities one can predict
from it. In 2009 Rotman and Eisenberg~\cite[after (7)]{re}
pointed out a gap in this approach. Can the matrix always be
chosen real for a repulsive gas?

Let $z$ be the activity, the weight for each particle in the
grand canonical ensemble. In thermal units the pressure $P$
and number density $\rho$ near zero have expansions
\[
 P(z)=\sum_{n\ge1} b_n z^n,\qquad
 \rho(z)=zP'(z)=\sum_{n\ge0}(-1)^n M_n z^{n+1},
 \qquad M_n=(-1)^n(n+1)b_{n+1}.
\]
Here $b_1=M_0=1$. The question concerns the \emph{density}
normalization in Baram~\cite[(5)]{toeplitz} and
Rotman and Eisenberg~\cite[(5)]{re}. Does there exist a real
symmetric tridiagonal matrix $J$, indexed from one, with
\begin{equation}\label{eq:return}
 M_n=(J^n)_{11}\qquad(n\ge0)?
\end{equation}
A walk on the positive integers can stay put or move by one
step. Give each step from $i$ to $j$ the weight $J_{ij}$.
The entry in~\eqref{eq:return} sums products of these weights
over walks of length $n$ that start and end at one.

Write $1-f(x)$ for the statistical weight of a pair at
displacement $x$. Repulsion here means a nonnegative pair
potential, possibly infinite, so $0\le f\le1$. We impose no
radial monotonicity unless stated.

\subsection{The answer}

No. Consider particles on a line that can sit three units
apart but cannot sit five units apart. This second forbidden
range can make the proposed return weights inconsistent with
the squared length of a real vector.

\begin{mainanswer}
On the line, forbid precisely the distances in
$[0,3)\cup[4,6)$. The Hankel matrix
$H_{17}=(M_{i+j})_{0\le i,j<17}$ has a negative direction.
No real symmetric tridiagonal matrix, finite or infinite,
satisfies~\eqref{eq:return}.
\end{mainanswer}

Indeed, $H_m=(M_{i+j})_{0\le i,j<m}$ would be the Gram matrix
of $e_1,Je_1,\ldots,
J^{m-1}e_1$. These vectors have finite support even if there is
no uniform bound on the entries of $J$. A negative quadratic
form is impossible for a Gram matrix. The same argument rules
out moments $\langle v,T^n v\rangle$ of a symmetric operator
on any real inner product space with all these powers defined.

Here exclusion resumes as distance increases. The example
therefore leaves open the case of a nonincreasing repulsion
in general, including ordinary hard spheres in three dimensions.

\subsection{Extensions}

Can we recover the matrix by removing the second forbidden
range? Keep a hard core and the same bound on the interaction
range as in Figure~\ref{fig:profiles}, but require the pair
weight to be nondecreasing with distance.
Precisely, let $a>0$, let $\tau$ be a probability measure on
$[a,2a]$ with $a=\min\op{supp}\tau$, and write
\[
 G(r)=\tau((-\infty,r]),\qquad 1-f(x)=G(|x|).
\]
Thus a gap of length $r$ is allowed with probability $G(r)$
if its required length is drawn from $\tau$. Every monotone
profile of this range has this form with the right-continuous
convention at jumps. This convention affects point masses in
an external field. Nonconsecutive particles in an allowed
configuration are at least $2a$ apart, so they have weight one.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(388,110)
\put(91,23){\line(1,0){284}}
\put(91,67){\line(1,0){284}}
\put(91,23){\line(0,1){30}}\put(91,67){\line(0,1){30}}
\put(87,23){\makebox(0,0)[r]{$0$}}\put(87,67){\makebox(0,0)[r]{$0$}}
\put(87,53){\makebox(0,0)[r]{$1$}}\put(87,97){\makebox(0,0)[r]{$1$}}
\put(87,38){\makebox(0,0)[r]{$p$}}
\put(0,82){\makebox(0,0)[l]{\small Shell}}
\put(0,39){\makebox(0,0)[l]{\small Shoulder}}
\put(211,7){\makebox(0,0){$3$}}
\put(251,7){\makebox(0,0){$4$}}
\put(331,7){\makebox(0,0){$6$}}
\put(376,7){\makebox(0,0)[r]{$r$}}
\qbezier[22](211,14)(211,56)(211,97)
\qbezier[22](251,14)(251,56)(251,97)
\qbezier[22](331,14)(331,56)(331,97)
\linethickness{1.1pt}
\put(91,67){\line(1,0){118}}\put(211,67){\circle{4}}
\put(211,97){\circle*{4}}\put(211,97){\line(1,0){38}}\put(251,97){\circle{4}}
\put(251,67){\circle*{4}}\put(251,67){\line(1,0){78}}\put(331,67){\circle{4}}
\put(331,97){\circle*{4}}\put(331,97){\line(1,0){44}}
\put(91,23){\line(1,0){118}}\put(211,23){\circle{4}}
\put(211,38){\circle*{4}}\put(211,38){\line(1,0){118}}\put(331,38){\circle{4}}
\put(331,53){\circle*{4}}\put(331,53){\line(1,0){44}}
\end{picture}
\caption{Pair weights as functions of distance. The shell
in the main theorem forbids a pair at distance five but permits
it at distance three. The square shoulder below has the same core
and range and never decreases in weight.}
\label{fig:profiles}
\end{figure}

Let $R_M$ denote the radius of the pressure series in $z$.

\begin{extension}[Monotone nearest-neighbour interactions]\label{th:monotone}
For every such gas there is a continuous strictly decreasing
function $D$ from $[0,\pi/a]$ onto $[0,1/R_M]$ such that
\begin{equation}\label{eq:monotone}
 M_n=\frac1\pi\int_0^{\pi/a} D(y)^{n+1}\,dy .
\end{equation}
In particular every Hankel matrix is positive definite.
There is a bounded real symmetric tridiagonal representation
and the pressure extends to $\mathbb C\setminus(-\infty,-R_M]$.
\end{extension}

The measure in this formula is explicit. Map $y$ to $D(y)$
and give it mass $D(y)\,dy/\pi$. This produces a probability
measure on $[0,1/R_M]$. Its moments are $M_n$. Multiplication by the coordinate
in the orthonormal polynomial basis then gives the required
matrix. Thus within this nearest-neighbour model the monotonicity
hypothesis suffices. We do not assert its necessity.

Does the reality of the bulk matrix force real zeros of the
partition function in every external field? A field can favour
particles near particular sites. Such local tests distinguish
weights that pass the same bulk test. Measure lengths in units of
the core, so $a=1$. Represent an external field by a finite
nonnegative Borel measure $\lambda$ on the line. Write
\begin{equation}\label{eq:field}
 Z_\lambda(z)=\sum_{n\ge0}\frac{z^n}{n!}
    \int_{\R^n}\prod_{i<j}G(|x_i-x_j|)\,d\lambda^{\otimes n}.
\end{equation}
Lebesgue measure on a bounded region gives the usual partition
function there. Atoms allow different activities at discrete sites.
The gap energy is $-\log G$, with value $+\infty$ when $G=0$.

\begin{extension}[Real zeros in every external field]\label{th:convex}
For a monotone profile as above with $a=1$, the following
conditions are equivalent.
\begin{enumerate}
\item The gap energy is convex. Equivalently,
\begin{equation}\label{eq:mid}
 G(x)G(x+2h)\le G(x+h)^2\qquad(x\in\R,\ h>0).
\end{equation}
\item For every finite nonnegative Borel measure $\lambda$,
all zeros of $Z_\lambda$ are real and strictly negative.
\item The same zero condition holds for every measure
supported on at most six sites.
\item It holds for Lebesgue measure restricted to any union
of at most six bounded intervals.
\end{enumerate}
\end{extension}

For example, a weight increasing linearly from zero to one
on $[1,2]$ satisfies~\eqref{eq:mid}. A square shoulder with
$G=p$ on $[1,2)$ and $0<p<1$ violates it. Take $x=1$ and
$h=1/2$. The inequality would say $p\le p^2$. In both cases
Theorem~\ref{th:monotone} gives a real matrix for the bulk
density. Only the first profile has real zeros in every field.

\subsection{Prior work}

Baram~\cite[(3) and (5)]{toeplitz} considered distinct
normalizations for the pressure and density.
Eisenberg and Baram~\cite[p.~4 of the preprint]{eb} describe
the matrix as real for systems with repulsive interactions only.
Rotman and Eisenberg~\cite[paragraph following (7)]{re} report
real entries through the computed orders and identify the
missing general proof. We use the broad nonnegative-potential
meaning of repulsion, as in the abstract of Baram and
Rowlinson~\cite{bar}. A condition on the direction of the
force would restrict the class further.

For rods, $\tau$ is concentrated at $a$ and $aP(z)=W(az)$,
where $W$ inverts $w\mapsto we^w$ at zero. In this case
\eqref{eq:monotone} gives the Stieltjes representation of $W'$
in~\cite[Theorem~3.3]{lambert}. The limiting distributions of
zeros for one-dimensional fluids in long uniform intervals
were studied by Penrose and Elvey~\cite{pe} and Niemeyer and
Weijland~\cite{nw}. A zero that occurs in one finite field
need not affect a bulk pressure.

For rods on discrete sites, the partition function is a
weighted independence polynomial of a unit interval graph.
Such graphs are claw-free, so the real-zero property also
follows from Leake and Ryder~\cite{lr}. In the recursion for
these rods, occupation at one site fixes a cutoff for the
preceding sites. Ahlberg and Alexandersson~\cite[Lemma~42]{ahl}
give interlacing for a nondecreasing sequence of such cutoffs.
Theorem~\ref{th:convex} allows a distribution of cutoffs. Its
criterion uses only the cumulative gap probabilities.

The main theorem and Theorems~\ref{th:monotone} and~\ref{th:convex}
occur in~\cite[Theorems~I, O, V and~X,
Sections~11, 17, 24 and~26]{collection}. The consecutive
ratios of the bulk coefficients are studied
in~\cite{companionM}. A ratio limit by itself does not decide
positivity of the Hankel matrices.

\subsection{Proof strategy}

Testing a long list of matrix entries would leave open the
possibility of a failure at the next step. We use a test that
can disprove the representation with finitely many coefficients.
If the matrix exists, the linear rule taking each monomial
$X^n$ to $M_n$ assigns a nonnegative value to every polynomial
square. The gaps between consecutive particles give a scalar
equation for the pressure. From it we compute the value of a
particular square by integer arithmetic.

A positive answer needs control at every order. For monotone
weights, the transform of a gap is an average over possible
exclusion distances. A complex curve on which that transform
is positive gives a measure whose moments are the $M_n$.

An external field can favour some positions over others. We order the arguments of the partition functions for
successive portions of a line of sites. The midpoint
inequality~\eqref{eq:mid} preserves this order under averaging.
When it fails, two facing triples of sites produce a quadratic
with nonreal roots.

\section{Proof of the main theorem}\label{sec:matrix}

The obstruction is a negative quadratic form in the density
coefficients. To certify its sign without rounding, we derive
an integer recursion from the allowed gaps. First we identify
the coefficients it computes with the bulk ones.

\subsection{The pressure and its coefficients}

Use the family
\begin{equation}\label{eq:shell}
 f_b(x)=\ind_{\{|x|<3\}\,\cup\,\{b\le |x|<6\}},\qquad 3\le b\le6.
\end{equation}
The subscript here is a distance. The main theorem uses $b=4$.
For any of our line gases let
\[
 A_n(L)=\frac1{n!}\int_{[0,L]^n}
             \prod_{i<j}(1-f(x_i-x_j))\,\prod_i dx_i,
 \qquad Z_L(z)=\sum_{n\ge0} A_n(L) z^n .
\]
For positive $z$ define $P(z)=\lim_{L\to\infty}L^{-1}\log
Z_L(z)$. To see that the limit exists, cut a long interval into
pieces of length $b_0>0$ and a remainder. Dropping factors between
pieces gives an upper bound by a product of partition functions.
The remainder contributes at most $b_0z$ to the logarithm, by
$1\le Z_L(z)\le e^{Lz}$. Thus the limit is the infimum of
$b_0^{-1}\log Z_{b_0}(z)$ over $b_0>0$.

Near zero these coefficients coincide with the usual Mayer
integrals
\begin{equation}\label{eq:connected}
 b_n=\frac1{n!}\int_{\R^{n-1}}
      \sum_{\Gamma\ {\rm connected}}
      \prod_{ij\in E(\Gamma)}(-f(x_i-x_j))\,dx_2\cdots dx_n,
 \qquad x_1=0.
\end{equation}
The graphs are simple and span $1,\ldots,n$. For clarity,
expanding the pair factors and grouping connected components
gives this connected sum integrated over $[0,L]^n$ for the
coefficient in $\log Z_L$. To pass to the limit use the
Penrose partition~\cite{penTree}. Root each graph at label one
and give each vertex as parent its least labelled neighbour one
level closer to the root. Each resulting tree admits arbitrary
additional edges within levels and to larger labelled possible
parents. Summing over these optional edges leaves factors
$1-f$ between zero and one. Thus the absolute value of the
connected sum is bounded by the sum of tree products of $f$.
With the root fixed, each product has integral
$(\int_\R f)^{n-1}$, by successive leaf integrations.
After division by $L$, integrating the anchor gives a fraction
of allowed translations tending to one. Dominated convergence
gives~\eqref{eq:connected}. The bound by
$n^{n-2}(\int_\R f)^{n-1}/n!$ for the normalized coefficients
gives uniform convergence on a disc about zero. Exponentiation
recovers $Z_L$ there, proving the asserted identification.

\subsection{The gap transform}

For~\eqref{eq:shell}, write $A_j(L)$ for the coefficient of
$z^j$ in the partition function on $[0,L]$. Nonconsecutive
particles in an allowed configuration are at distance at
least six. Put $g=1-f_b$. For $n\ge0$, $s>0$,
\begin{equation}\label{eq:gapint}
 \int_0^\infty e^{-sL}A_{n+1}(L)\,dL
  =s^{-2}\Omega_b(s)^n,\qquad
 \Omega_b(s)=\frac{e^{-3s}-e^{-bs}+e^{-6s}}s.
\end{equation}
Indeed, choose the leftmost particle. Its label cancels the
factor $n+1$ in the factorial, ties having weight zero. After
translation to put it at zero, the remaining box has length
$L-y$, where $y$ is its original position. The integration
over $y$ contributes $1/s$. Each subsequent choice of a
leftmost particle at distance $y$ from the preceding one
contributes $\int_0^\infty e^{-sy}g(y)\,dy=\Omega_b(s)$.
The remaining empty interval contributes $1/s$.

For positive $z$ the integral of the partition function converges
when $s>P(z)$ and diverges when $s<P(z)$. Indeed the exponential growth rate in length is $P(z)$.
For $s>P(z)$ the integrand is bounded at large $L$ by
$e^{-(s-P(z))L/2}$, and for $s<P(z)$ it grows exponentially.
Tonelli's theorem and~\eqref{eq:gapint} identify convergence
with $z\Omega_b(s)<1$. As a Laplace transform of the allowed
gap indicator, $\Omega_b$ decreases continuously from infinity
to zero for $s>0$. Thus $P(z)>0$ and $z\Omega_b(P(z))=1$. Clear the
denominator and use the analytic germ of $P$ at zero. With
$q(x)=-P(-x)$,
\begin{equation}\label{eq:qgap}
 q=x(e^{3q}-e^{bq}+e^{6q}),\qquad q'=\sum_{n\ge0} M_n x^n.
\end{equation}

\subsection{An exact negative square}

Define a linear functional $\mathcal L$ on real polynomials by
$\mathcal L(X^n)=M_n$. If $J$ satisfied~\eqref{eq:return}, then
$\mathcal L(p^2)=\|p(J)e_1\|^2$ for every real polynomial $p$.
To contradict this, take the polynomial
\[
 p(X)=\prod_{a\in A}(5X-a),\qquad
 A=(1,3,7,12,17,24,30,37,44,51,57,62,67,70,72,72),
\]
where both occurrences of $72$ are included. For $b=4$ we have
\begin{equation}\label{eq:shelltest}
 \mathcal L(p^2)<0 .
\end{equation}
Here is a reproducible integer calculation of the sign. Set
$U_n=n!M_n$ and $D_{r,n}=n![x^n]\exp(rq)$. By~\eqref{eq:qgap}
and differentiation,
\begin{align*}
 D_{r,0}&=1, \qquad
 U_n=(n+1)(D_{3,n}+D_{6,n}-D_{4,n}),\\
 D_{r,n+1}&=r\sum_{j=0}^n\binom nj U_j D_{r,n-j}.
\end{align*}
For example $U_0,U_1,U_2,U_3$ are $1,10,237,8936$.
The following loop evaluates $32!\,\mathcal L(p^2)$.
\begin{quote}\ttfamily\small
D[r,0] = 1 for r in (3,4,6)\\
S = 0\\
for n = 0,...,32:\\
\hspace*{1em}U[n] = (n+1)*(D[3,n]+D[6,n]-D[4,n])\\
\hspace*{1em}S = S + (32!/n!)*U[n]*coeff(p*p,n)\\
\hspace*{1em}for r in (3,4,6):\\
\hspace*{2em}D[r,n+1] = r*sum(binomial(n,j)*U[j]*D[r,n-j],j=0,...,n)
\end{quote}
The result lies strictly between $-10^{75}$ and $-10^{74}$.
An independent expression follows from Lagrange inversion,
$M_n=[t^n](e^{3t}-e^{4t}+e^{6t})^{n+1}$.
Using the coefficients of $p$ in increasing order as a vector
in $\R^{17}$ gives a negative direction of $H_{17}$ and
proves the main theorem.

\section{A positive moment formula for monotone repulsion}\label{sec:mono}

The gap transform still determines the pressure. To prove
Theorem~\ref{th:monotone}, we need a positive measure that
works for every order at once. We construct its support by
following a curve in the complex plane along which the
transform stays real and positive.

\subsection{A curve of constant argument}

Choose the right-continuous
representative of $1-f$ on the positive half-line. It is the
distribution function of a probability measure $\tau$ supported
on $[a,2a]$, with $a=\min\op{supp}\tau$. Put
$F(s)=\int e^{ts}\,d\tau(t)$. Interchanging the gap and
threshold integrals gives $\Omega(p)=F(-p)/p$ for $p>0$.
In an allowed configuration nonconsecutive particles are
at distance at least $2a$. Thus the argument
of~\eqref{eq:gapint} gives
\[
 P(z)=zF(-P(z)) \qquad(z>0).
\]
The positive root is simple and unique by strict monotonicity,
so the pressure is real analytic for positive $z$.

We look for the curve on which $F(s)/s$ is positive and real.

Write $s=u+\ii y$ with $0<y<\pi/a$. The arguments of the
integrands lie between $ay$ and $2ay$, an interval of length
less than $\pi$. After rotation by $-3ay/2$ their real
parts are strictly positive. Thus $F(s)\ne0$ and there is a continuous choice
$\theta(u,y)=\arg F(s)$ in this interval. The function
$\theta(u,y)-\arg s$, using $0<\arg s<\pi$, is strictly
increasing in $u$. Indeed, for $g=F'/F-1/s$,
\[
 \Im g(s)=\frac{y}{|s|^2}+
 \frac{\iint (t-v)\sin((t-v)y)e^{(t+v)u}\,d\tau(t)d\tau(v)}
      {2|F(s)|^2}>0 .
\]
As $u\to-\infty$, $\theta(u,y)\to ay$ because exponential
tilting concentrates $\tau$ at its left endpoint. Thus the
difference starts negative, and it is positive for large
positive $u$. There is a unique real analytic $u=u(y)$
where it vanishes. Set
\[
 s(y)=u(y)+\ii y,\qquad D(y)=F(s(y))/s(y)>0.
\]
Since $g(s)(u'+\ii)$ is real,
$(\log D)'=-|g|^2/\Im g<0$.

\subsection{Endpoints of the arc}

As $y\downarrow0$, the bounds on the argument place $u(y)$
between $y\cot(2ay)$ and $y\cot(ay)$ for $2ay<\pi$. Every limit $u$ solves
$uF'(u)=F(u)$, by dividing the argument equation by $y$.
The root is unique since $(uF'-F)'=uF''>0$ for $u>0$.
The equation divided by $y$ is real analytic at the endpoint
with nonzero $u$ derivative there, so the curve extends
smoothly to the positive axis. As $y\uparrow\pi/a$ the upper
bound $u(y)\le y\cot(ay)$ forces $u(y)\to-\infty$ and
$D(y)\to0$.

\subsection{Integrating the pressure derivative}

The arc remains to the left of a vertical line $\Re s=M$
with $M>0$. On the half-plane $\Re s<M$ both $F$ and $F'$
are bounded by compact support. Take $z>0$ small enough that
$z\sup|F'|<1$ there. Write $p=P(z)$. The only pole of
\[
 T(s)=\frac{F(s)}{s+zF(s)}
\]
in this half-plane is $-p$, since $s\mapsto-zF(s)$ is
Lipschitz with constant strictly less than one there.
The pole is simple and its residue is
$A=F(-p)/(1+zF'(-p))=P'(z)$.

After subtracting $A/(s+p)$ the function is holomorphic
on the half-plane. It has a primitive $J$ there which is real
on the real axis, by reflection and normalization. Thus
$J(s)+A\log(s+p)$ is a primitive of $T$ in the upper
half-plane to the left of the vertical line. Along the arc
the imaginary part of its derivative with respect to $y$ is
$D(y)/(1+zD(y))$, since $s'(y)=u'(y)+\ii$. The imaginary
part of the primitive starts at zero. As $y\uparrow\pi/a$
that of the logarithm tends to $\pi$ and that of $J$
tends to zero. For the latter, integrate $J'$ on the vertical
segment from $u(y)$ to $s(y)$. Its length is bounded
and $|F(s)|\le e^{a\Re s}$ for $\Re s<0$, so $J'$ tends
uniformly to zero on the segment. Therefore
\begin{equation}\label{eq:montder}
 P'(z)=\frac1\pi\int_0^{\pi/a}\frac{D(y)}{1+zD(y)}\,dy .
\end{equation}
Comparing Taylor coefficients at zero by the uniformly
convergent geometric series proves~\eqref{eq:monotone}.

\subsection{The matrix and the continuation}

Taking $n$th roots gives $D(0)=1/R_M$. Indeed, the integral
is at most $D(0)^{n+1}/a$ after division by $\pi$, while
any interval $[0,\epsilon]$ in the parameter range contributes
at least $\epsilon D(\epsilon)^{n+1}/\pi$. Use continuity
at zero and the root test for $P'$.

The pushforward of $D(y)\,dy/\pi$ by $D$ is a probability
measure since $M_0=1$. Continuity and strict decrease of $D$
give it infinite support. In its
orthonormal polynomial basis multiplication by the coordinate
has a real symmetric tridiagonal matrix of norm at most
$1/R_M$, with the constant polynomial first. For orthonormal
polynomials $p_i,p_j$ of degrees $i,j$, the inner product of
$Xp_i$ with $p_j$ vanishes when $j>i+1$, and symmetry deals
with $i>j+1$. Iterating multiplication gives~\eqref{eq:return}.
The square
norm of every nonzero polynomial is positive. Finally
\[
 P(z)=\frac1\pi\int_0^{\pi/a}\log(1+zD(y))\,dy
\]
gives the continuation on the slit plane by~\eqref{eq:montder}.
It agrees with the physical pressure throughout the positive
axis by real analyticity.

\section{A convexity test for arbitrary external fields}\label{sec:convex}

An external field destroys translation invariance. In place
of a single gap transform, we use a recursion that records how
much of the line is available to the left of an occupied site.
The proof of Theorem~\ref{th:convex} turns on the sign of the
cross terms when comparing two consecutive recursions.

\subsection{A recursion for discrete sites}

The factor $G$ is
right-continuous and positive on $(1,\infty)$, and $G=0$
below one. To pass from~\eqref{eq:mid} to convexity, take two
points where $G>0$. Iterate the midpoint inequality for
$\log G$ and approximate a convex combination from the right
by dyadic combinations of the same points. Right continuity
gives concavity, including at the lower endpoint if it belongs
to the positive set. The converse follows by taking midpoints.

First assume~\eqref{eq:mid}. We will discretize both positions
and the threshold law. The finite recursion below is useful
because it preserves a sector containing the relevant complex
partition functions.

Take sites $0,1,\ldots$ with nonnegative weights $b_i$.
A gap of $j$ sites has weight
$\Prb(m+1+K\le j)$, where $K$ has probabilities $w_0,\ldots,w_m$
on $\{0,\ldots,m\}$. Write $C_i=\Prb(K\le i)$. Assume
\begin{equation}\label{eq:gridconcave}
 C_i C_{j+1}\le C_{i+1}C_j\qquad(0\le i\le j).
\end{equation}
Let $Z_n$ be the partition function on sites strictly below
$n$, with $Z_n=1$ for $n\le0$. Separating configurations
according to occupation of the last site gives
\begin{equation}\label{eq:lags}
 H_n=\sum_{k=0}^m w_k Z_{n-m-k},\qquad
 Z_{n+1}=Z_n+b_n z H_n\qquad(n\ge0).
\end{equation}
Indeed, if site $n$ is occupied, integrate out its threshold
$K$. For a fixed value $k$, earlier particles must lie at
sites strictly below $n-m-k$. With that restriction only
the nearest earlier particle can contribute a gap factor,
since two successive admissible gaps span at least $2m+2$
sites. This proves the recursion with all pair factors present.
No site can be occupied twice.

\subsection{Ordering the delayed sums}

Fix $\Im z>0$ and put $\theta=\arg z\in(0,\pi)$.
Write $[u,v]=\Im(\bar u v)$ and $u\preceq v$ if $u,v\ne0$
and $v$ is in the closed sector from $u$ to $zu$, in the
positive direction. In formulas this means $[u,v]\ge0$
and $[v,zu]\ge0$. Nonzero vectors in a common sector of
aperture $\theta$ are ordered there by the sign of $[u,v]$.
Their convex combinations stay in the sector and avoid zero.

\begin{lemma}\label{lem:order}
Under~\eqref{eq:gridconcave} all $Z_n,H_n$ are nonzero and
\begin{align}
 Z_i&\preceq Z_j &&(i\le j\le i+m+1),\label{eq:ordered}\\
 H_n&\preceq Z_i &&(n-m\le i\le n).\label{eq:retarded}
\end{align}
Here and below a negative subscript may be replaced by zero.
\end{lemma}

\begin{proof}
Induct on $n$, maintaining~\eqref{eq:ordered} through $j=n$,
\eqref{eq:retarded} through $n$, and
$[H_j,H_{j+1}]\ge0$ for $0\le j<n$. They hold at zero.
For $n-m\le i\le n$,
\[
 Z_i\preceq Z_n,\qquad Z_i\preceq zH_n,
\]
where the second relation follows by completing the turn in
\eqref{eq:retarded}. Hence $Z_{n+1}$ is a nonzero vector in
each of these sectors by~\eqref{eq:lags}. It belongs to the
sector from $H_n$ to $zH_n$ as well.

Put $r=\max(0,n-2m)$. Both $H_n$ and $H_{n+1}$ are convex
combinations of vectors $Z_j$ with $r\le j\le r+m+1$.
They therefore belong to the same sector, based at $Z_r$.
To order them, put
\[
 X_i=Z_{n+1-m-i}-Z_{n-m-i}\quad(0\le i\le m),
 \qquad X_{m+1}=Z_r .
\]
We claim $[X_j,X_i]\ge0$ when $i\le j$. Each nonzero difference
is $b_k zH_k$ with $k=n-m-i$ in $[r,r+m]$ and $k\le n$.
For those indices, $Z_r\preceq zH_k$ by~\eqref{eq:retarded}.
Within this common sector the $zH_k$ are ordered by the
induction hypothesis on adjacent pairs, since multiplication
by $z$ preserves orientation. This proves the claim, including
the last vector $Z_r$.

Summation by parts gives
\[
 H_n=\sum_{i=0}^{m+1} C_{i-1}X_i,\qquad
 H_{n+1}=\sum_{i=0}^{m+1} C_i X_i,
 \qquad C_{-1}=0,\quad C_m=C_{m+1}=1.
\]
Pairing the cross terms gives
\[
 [H_n,H_{n+1}]
  =\sum_{0\le i<j\le m+1}
    (C_{j-1}C_i-C_{i-1}C_j)[X_j,X_i]\ge0.
\]
This is the step at which log concavity of the cumulative
probabilities enters. Requiring the masses themselves to be
log concave with interval support would be stronger.

It follows that $H_n\preceq H_{n+1}$. Moreover
$[H_{n+1},Z_{n+1-m}]\ge0$ by averaging~\eqref{eq:ordered}.
The vectors $H_{n+1}$ and $Z_i$ for $n+1-m\le i\le n+1$
are in the sector based at $H_n$. Their order there gives
\eqref{eq:retarded} at the next index.
\end{proof}

\subsection{Passing to a Borel measure}

For $m\ge1$ send $x\in\R$ to the site
$\max(0,\lfloor(m+1)(x+m)\rfloor)$ and retain the sites below
$(m+1)^3$. Give each site the mass of its preimage. Take
$K=\lfloor m(T-1)\rfloor$ for a random threshold $T$ with
law $\tau$. Then
\[
 C_i=G\big((1+(i+1)/m)-\big)\quad(i\ge0).
\]
These numbers are strictly positive since the left endpoint
of the support is one. The left limits satisfy~\eqref{eq:mid}
by translation from below. Thus $C_{i+1}/C_i$ decreases
weakly, giving~\eqref{eq:gridconcave}.

For fixed positions of gap $d$, the site gap differs from
$(m+1)d$ by less than one for large $m$. For $d<T$
the rounded gap eventually fails the test. For $d\ge T$
it is at least
\[
 \lfloor (m+1)d\rfloor\ge 1+\lfloor mT\rfloor=m+1+K .
\]
This includes equality at every atom of the threshold law.
Dominated convergence, first over thresholds and then over
positions, gives convergence of all coefficients. The bound by
$\lambda(\R)^n/n!$ gives locally uniform convergence. By
Lemma~\ref{lem:order} and Hurwitz's theorem the limit has no
zeros in the upper half-plane, since its value at zero is one.
Conjugation and positivity on the nonnegative axis prove
sufficiency.

\subsection{Necessity from facing triples}

Suppose $G(x)G(x+2h)>G(x+h)^2$ for $h>0$. Then $x\ge1$
and $x+h<2$, hence $h<1$. Put $d=1+h/2$ and $a=G(d)>0$.
Use the following locations and weights, with $t>0$.
\[
 \begin{array}{c|ccc|ccc}
 \text{location}&-d&-h&0&x&x+h&x+d\\
 \text{weight}&t&t^2a&t&t&t^2a&t
 \end{array}
\]
In each triple, the middle site excludes both endpoints.
The endpoints are allowed together with factor $a$.
Group configurations on each side by the occupied site nearest
the other triple. The respective weights for no occupation or
the outer site alone, the middle site, and the inner site
possibly accompanied by the outer site, are
\[
 A=1+tz,\qquad B=t^2az,\qquad C=tz+t^2az^2 .
\]
Only the two nearest occupied sites across the gap can interact.
The partition polynomial is therefore
\[
 A^2+2A(B+C)+G(x+2h)B^2+2G(x+h)BC+G(x)C^2.
\]
The factorial in $Z_\lambda$ cancels the number of orders of
each subset, since repeated positions have weight zero.
Division by $t^4$ gives, locally uniformly as $t\to\infty$,
\[
 a^2 z^2 \big(G(x+2h)+2G(x+h)z+G(x)z^2\big).
\]
The strict failure of~\eqref{eq:mid} says exactly that the
quadratic has negative discriminant. By Hurwitz's theorem the zero in the upper
half-plane persists for large finite $t$. This proves the
necessity of~\eqref{eq:mid} already for fields on six sites.

\subsection{Uniform activity on separated intervals}

It remains to remove the point masses in this last test. Let
$\lambda=\sum b_j\delta_{x_j}$ be the measure on distinct sites
just constructed, with positive weights and a nonreal zero in
the upper half-plane. Take $u=1/(m+1)$ and replace each site by
\[
 I_j=[(1+u)x_j,(1+u)x_j+u^2b_j).
\]
The intervals are disjoint for large $m$. Write $D_m$ for their
union. The measure $u^{-2}{\bf1}_{D_m}\,dx$ is the image of the
fixed measure that gives label $j$ mass $b_j$ and an independent
uniform mark $s$ in $[0,1)$, under the map
$(j,s)\mapsto(1+u)x_j+u^2b_js$.

Every distance converges to the distance between its labels.
For distinct sites the positive first-order dilation dominates
the displacements of order $u^2$, so the convergence is from
above. This ensures convergence of the Boltzmann factors even
at jumps of $G$. Points with the same label have limiting
distance zero. Dominated convergence therefore gives convergence
of each partition coefficient. The exponential majorant from
the common mass gives
$Z_{D_m}(u^{-2}z)\to Z_\lambda(z)$ locally uniformly.
Hurwitz's theorem gives a zero in the upper half-plane for all
sufficiently large $m$. Endpoints have zero Lebesgue measure.

Thus failure of~\eqref{eq:mid} produces a nonreal zero for
Lebesgue measure on a union of six intervals. The other
implication follows by specializing~\eqref{eq:field}.
This proves Theorem~\ref{th:convex}.

\section{Discussion}

\subsection{Mathematical implications and limitations}

The shell shows why a list of real entries at low orders can
be misleading. Monotonicity in the nearest-neighbour range
gives control at all orders, yet even a monotone shoulder
can have nonreal partition zeros in a field. The bulk
measure and the test by external fields therefore carry
different information.

For the monotone model one can extrapolate the matrix entries.
Choose the orthonormal polynomials with positive leading
coefficients, so the off-diagonal entries of $J$ are positive.
Put $B=1/R_M$. Then
\[
 \lim_{n\to\infty}J_{nn}=B/2,\qquad
 \lim_{n\to\infty}J_{n,n+1}=B/4.
\]
Indeed $D$ has strictly negative derivative in the interior.
The spectral measure of the first coordinate therefore has
positive density $-D(y)/(\pi D'(y))$ at $D(y)$ throughout
$(0,B)$. The support is $[0,B]$, and the first coordinate
is cyclic by the polynomial construction. Thus $4J/B-2I$
has essential spectrum $[-2,2]$ with spectral density positive
almost everywhere on this interval. The stated limits follow
from the Denisov--Rakhmanov theorem~\cite[Theorem~2.9]{csz}.

\subsection{Open questions and promising directions}

Does every nonincreasing radial repulsion admit a real matrix?
Even on the line, extending the range beyond twice the core
length allows more than one preceding particle to affect the
next gap. The scalar equation behind~\eqref{eq:montder} then
has to account for earlier gaps. For a constant shoulder of range strictly
between two and three core lengths, only the preceding gap
needs to be retained. Can an integral operator on that gap
replace the scalar transform?

For ordinary hard spheres in three dimensions the reality
question remains open. A negative Hankel direction would settle
it. A positive answer requires control of all orders.

Theorem~\ref{th:convex} raises a finite-volume question.
When convexity fails, what is the smallest number of separated
intervals needed to witness a nonreal zero? The facing triples use the central
site on each side to force a quadratic in the limit. It is
unclear whether fewer sites can force the same failure.

\subsection{AI usage}

Generative AI (OpenAI Codex, GPT-6) assisted with the search
for a negative square, the positive moment formula and the
external field criterion. Its use included literature searches,
exposition, computations, Lean formalization and independent
reviews of the proofs and their formal scope. No human
verification is claimed.

\subsection{Lean formalization}

The Lean~4 formalization~\cite{lean} uses the signed graph
integrals~\eqref{eq:connected}. It identifies the series with
the pressure from finite intervals, using positive integer
lengths for the limit. The pressure equation, the integer
certificate and the obstruction even without a bound on the
entries are covered by \texttt{shellPressure}, \texttt{negativeSquare}
and \texttt{gapNoJacobi}. For monotone profiles it proves the
integral formula, strict Hankel positivity, the tridiagonal
representation and the slit-plane continuation. Boundedness is
expressed by a uniform norm bound on the finite principal blocks.

The field statements use the midpoint condition~\eqref{eq:mid}
and include the atomic witness and the interval test. Its
equivalence with convexity by right continuity, the passage
from finite blocks to a bounded operator and the application
of the Denisov--Rakhmanov theorem are given in the text. The
finite checks compute the shell moments independently of the
formal proof.

\end{document}